\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,top=29mm,bottom=29mm,left=31mm,right=31mm,headheight=14pt]{geometry}
\usepackage{microtype,fancyhdr}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A strict bound on Theta in the new derived model under covering},
 pdfauthor={Suhan Li},pdfsubject={Set theory, determinacy and forcing axioms},
 pdfkeywords={derived model, Woodin cardinal, PFA, LSA, covering matrix}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Rs}{\mathbb R^*}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\SSS}{\mathbb S}
\newcommand{\TT}{\mathbb T}
\newcommand{\UU}{\mathbb U}
\newcommand{\A}{\mathcal A}
\newcommand{\CP}{\mathsf{CP}}
\newcommand{\PFA}{\mathsf{PFA}}
\newcommand{\MM}{\mathsf{MM}}
\newcommand{\LSA}{\mathsf{LSA}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\AD}{\mathsf{AD}}
\newcommand{\ADR}{\mathsf{AD}_{\mathbb R}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\OD}{\mathrm{OD}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\Col}{\operatorname{Coll}}
\newcommand{\cf}{\operatorname{cf}}

\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\leW}{\leq_{\mathrm W}}
\newcommand{\acts}{\Vdash}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A strict bound on \(\Theta\) in the\\[3pt]
new derived model under covering\par}
\vspace{13pt}
{\large Suhan Li\par}
\vspace{5pt}
{\small Preprint \(\cdot\) Version 1 \(\cdot\) 29 December 2026\par}
\end{center}

\begin{abstract}
Let \(\kappa\) be a singular limit of Woodin cardinals. We prove that
\(\mathsf{CP}(\kappa^+,\operatorname{cf}(\kappa))\) implies
\(\Theta^{D(V,\kappa)}<(\kappa^+)^V\) for the new derived model, with
no assumption on the Largest Suslin Axiom. In particular, the Proper
Forcing Axiom gives the strict bound when \(\operatorname{cf}(\kappa)=\omega\).
The key step uses two copies of a bounded part of the collapse. A single
name for a continuous reduction works for all finite changes of one copy
that respect a fixed condition. We also prove a preservation theorem for
the new derived model and use it to separate the strict bound from the
covering property at singular cardinals of uncountable cofinality.
\end{abstract}

\section{Introduction}

Work in \(V\models\ZFC\). Let \(\kappa\) be a limit of Woodin cardinals,
\(\lambda=\cf^V(\kappa)\), and \(\mu=(\kappa^+)^V\). For the new derived
model \(D=D(V,\kappa)\) of Definition~\ref{def:model}, put
\[
 \Theta^D=\sup\{\alpha\in\Ord : D\models
                   \exists f\,(f\colon\R\onto\alpha)\}.
\]
Both sides of the comparison with \(\mu\) are ordinals in the collapse
extension. The restriction to the ground successor matters when \(\kappa\)
is singular.

Levinson, Trang and Wilson \cite[Conjecture~1.1(1)]{LTW} ask whether
\(\PFA\) implies \(\Theta^D<\mu\). Their Theorem~2.4 proves the bound from
a covering property of Viale and \(D\not\models\LSA\), where \(\LSA\)
is the Largest Suslin Axiom. We remove the second hypothesis.

\begin{theorem}\label{thm:main}
Suppose that \(\kappa\) is a singular limit of Woodin cardinals.
If \(V\models\CP(\mu,\lambda)\), then \(\Theta^D<\mu\).
\end{theorem}

\begin{corollary}\label{cor:pfa}
Suppose that \(\kappa\) is a limit of Woodin cardinals.
Each of the following hypotheses implies \(\Theta^D<(\kappa^+)^V\).
\begin{enumerate}
\item \(\PFA\) holds and \(\cf(\kappa)=\omega\).
\item There is a strongly compact cardinal \(\tau\) with
      \(\cf(\kappa)<\tau<\kappa\).
\end{enumerate}
\end{corollary}

\begin{proof}
Apply Viale's covering theorems \cite[Theorems~10 and~11]{Viale},
as in \cite[Corollaries~2.12 and~2.13]{LTW}. For the first case
\(\PFA\) implies the P-ideal dichotomy and \(\mu>2^\omega\).
For the second case \(\lambda<\tau\leq\mu\). Appendix~\ref{app:pid}
gives a direct check for the particular matrix used here.
\end{proof}

The obstruction in \cite[Claim~2.5 and footnote~8]{LTW} is a uniform
bound on the stages at which reduction codes appear. Individual bounds
can be cofinal in \(\kappa\), even for a countable list. We keep the
covering argument of that paper. We change how its invariant parameter
is obtained. We compare two independent parameters in one derived model,
choose a name for a reduction, and only then vary the source generic.
The target stays fixed throughout. The resulting table of reductions
has a code among the derived reals.

Section~\ref{sec:pres} gives a second use of comparison in a common
derived model. We prove that certain forcing extensions of the ground
leave \(D\) unchanged. In Section~\ref{sec:sep} we combine preservation
with a forcing of Lambie-Hanson and Rinot to obtain \(\Theta^D<\mu\)
together with \(\neg\CP(\mu,\lambda)\) at uncountable cofinality.
The implication from \(\PFA\) alone for arbitrary cofinality remains open
in this argument.

\section{The collapse and its derived reals}\label{sec:basic}

Write \(\PP=\Col(\omega,{<}\kappa)\). A condition is a finite function
on pairs \((\xi,n)\), where \(\omega\leq\xi<\kappa\) and \(n<\omega\),
whose value at \((\xi,n)\) is below \(\xi\). Stronger conditions extend
weaker ones. Write \(\PP_\gamma\) for the part below \(\gamma\) and
\(\PP_{[\gamma,\eta)}\) for the part on the indicated interval.
We identify generics with their union functions.

\begin{definition}\label{def:model}
For a \(V\)-generic \(G\) for \(\PP\), let
\[
 R_\gamma=\R^{V[G\res\gamma]},\qquad
 \Rs=\bigcup_{\gamma<\kappa}R_\gamma,\qquad
 M=V(\Rs)=\bigcup_{\alpha\in\Ord}L(V_\alpha^V,\Rs).
\]
We use Baire space for \(\R\) and fix a recursive pairing homeomorphism
\(\R^2\cong\R\). The new derived model is
\[
 \A=\{A\in M:A\subseteq\Rs\ \text{and}\ L(A,\Rs)\models\AD^+\},
 \qquad D=L(\A,\Rs).
\]
Here the constructible models contain the specified sets and their
transitive closures. We suppress the generic from the notation.
\end{definition}

The model \(M\) is the least inner model of \(\ZF\) containing \(V\)
and \(\Rs\) \cite[Definition~2.5]{HS}. For the collapse here its sets
of reals agree with those of
\(\HOD^{V[G]}_{V\cup\Rs\cup\{\Rs\}}\), the presentation used in
\cite[Definition~2.1]{LT} and \cite[Definition~5.1]{LSW}. See
\cite[before Theorem~6.6]{History} and Appendix~\ref{app:models} below.
The reals of \(M\) are exactly \(\Rs\), by homogeneity of the tail
after the real parameters have appeared. The definition of
\(\A\) can be carried out in \(M\), since \(L(A,\Rs)\) is absolute between
the ambient models in question. Thus \(D\subseteq M\). Woodin's derived
model theorem gives \(D\models\AD^+\) and \(\R^D=\Rs\)
\cite[Definition~2.1]{LT}.

\begin{lemma}\label{lem:stages}
We have \(\omega_1^D=\kappa\) and \(\Theta^D\leq\mu\). Each \(R_\gamma\)
belongs to \(D\) and is countable there. Every sequence of reals of
length \(\omega\) in \(D\) has range contained in some \(R_\gamma\).
\end{lemma}

\begin{proof}
The cardinal \(\kappa\) is strong limit. For each \(\gamma<\kappa\)
there is in \(V\) a list of fewer than \(\kappa\) nice \(\PP_\gamma\)-names
covering all the reals of that stage. A later bounded coordinate makes
the list countable. The resulting sequence of reals is coded by a single
real in \(\Rs\), so \(D\) can recover the sequence and its range. Conversely,
a sequence of reals in \(D\) has a real code in \(D\), which occurs at a
bounded stage and can be decoded there.

Every ordinal below \(\kappa\) has a real code for a well-order at a
bounded stage. No \(R_\gamma\) contains a code for \(\kappa\), since
\(|\PP_\gamma|^V<\kappa\). Well-foundedness for these codes is absolute
by the existence of rank functions. This proves the assertion about
\(\omega_1^D\). Finally the union of the ground lists of names has size
at most \(\kappa\) in \(V\). The forcing \(\PP\) has size \(\kappa\)
and preserves the cardinal \(\mu\). Hence \(|\Rs|^{V[G]}<\mu\), ruling
out a surjection onto \(\mu\) in \(D\).
\end{proof}

\paragraph{Uniform definitions in the forcing language.}
For clarity, one can name \(D\) uniformly using only set parameters.
Let \(N\in V\) be the union of the lists in Lemma~\ref{lem:stages},
viewed as \(\PP\)-names. Every subset of \(\Rs\) in \(V[G]\) has a name
contained in \(N\times\PP\), using the pairs for which the condition
forces membership. For each such name \(\sigma\) in \(V\) and condition
\(p\), take the least \(\alpha\), if any, with
\[
 p\acts \sigma\in L(\check V_\alpha^V,\dot{\R}^{*}).
\]
Here \(\check V_\alpha^V\) denotes the check name for the ground set
\(V_\alpha^V\). Choose a ground ordinal \(\rho\) above all these ordinals.
The truth lemma at each individual level and the nesting of the models
give, in every extension,
\[
 \mathcal P(\Rs)\cap M=\mathcal P(\Rs)\cap L(V_\rho^V,\Rs).
\]
Consequently the generator \(\A\) and each fixed assertion relativized
to \(D\) can be expressed using \(V_\rho^V\) and \(\Rs\) as parameters.
In particular, comparisons made below in a fixed full extension do not
require absoluteness of arbitrary formulas between different extensions.

\section{One name for a family of reductions}\label{sec:orbit}

For \(A\subseteq\R\) in a model of \(\AD^+\), let
\[
 \Theta(A)=\sup\{\alpha:\text{some } f\colon\R\onto\alpha
                  \text{ is }\OD(A,x)\text{ for some }x\in\R\}.
\]
We compute this quantity in \(D\). If \(D\not\models\ADR\), there is
\(A\in D\) with \(\Theta(A)=\Theta^D\). Indeed, in the Solovay sequence
the final level is then initial or a successor
\cite[Definition~2.3 and Remark~2.4]{LT}. At the initial level take
\(A=\varnothing\). At a successor \(\theta_{\iota+1}\) take a set of
Wadge rank \(\theta_\iota\). No descriptive complexity restriction on
this set will be needed.

A \emph{finite change} of a collapse generic alters its values on only
finitely many arguments. Each changed generic is generic over the same
ground, since the change can be made by finitely many transpositions of
possible values from \(V\). It yields the same full extension and the
same extension at every cut. These statements also hold for products
with two copies of an initial block.

\begin{lemma}[An invariant parameter]\label{lem:orbit}
Suppose a condition forces that \(\Theta^D=\mu\) and that some set
\(A\) of reals in \(D\) has \(\Theta(A)=\Theta^D\). There is a presentation
\[
 \UU=\PP_\gamma\times\PP_\gamma\times\PP_{[\gamma,\kappa)}
\]
of the collapse and a name for a set \(B\subseteq\Rs\) such that
some condition of \(\UU\) forces
\(B\in D\) and \(\Theta(B)=\Theta^D=\mu\).
The interpretation of the name is invariant under all finite changes
of the three generics, including changes that leave the condition.
\end{lemma}

\begin{proof}
\emph{Choosing the definition.}
In an extension witnessing the hypothesis choose \(A\). Since
\(A\in M\), there are \(a\in V\), \(r\in\Rs\) and a fixed formula
\(\varphi\) such that
\[
 A=\{z\in\Rs: V[G]\models\varphi(z,a,r,\Rs)\}.
\]
We bundle ordinal parameters into \(a\) and a finite tuple of reals into
\(r\). Choose a bounded name \(\dot r\) for \(r\). By the truth lemma,
after strengthening we have \(p\) forcing that \(\dot r\) is a real and
that the set so defined belongs to \(D\) and witnesses the hypothesis.
Choose \(\gamma<\kappa\) large enough for both \(p\) and \(\dot r\).
With \(h\) the first generic block and \(W\) the \emph{full} extension,
write
\begin{equation}\label{eq:section}
 A_h=\{z\in\Rs:W\models\varphi(z,a,\dot r^h,\Rs)\}.
\end{equation}
The model in which we evaluate \(\varphi\) is important here.

\emph{Two copies.}
Put \(\TT=\PP_{[\gamma,\kappa)}\). The forcing \(\PP_\gamma\times\TT\)
can be absorbed into \(\TT\) by a change supported on a bounded interval.
To see this, match each \(\xi\in[\omega,\gamma)\) to a distinct
\(\eta_\xi\in[\gamma,\delta_0)\) for a suitable \(\delta_0<\kappa\).
On a dense set the two finite functions at a matched pair have the same
domain in \(\omega\). Combine their values using a ground bijection
\(\xi\times\eta_\xi\to\eta_\xi\). Decoding gives the inverse dense
presentation. At every cut above \(\delta_0\) the generated extensions
agree.

Write \((h,k,t)\) for the generics for \(\UU\). Absorbing \(k\) into
\(t\) keeps \(h\) fixed. Absorbing \(h\) into \(t\) keeps \(k\) fixed.
The full universe \(W=V[h,k,t]\), the set \(\Rs\), and therefore \(D\)
are the same in both presentations. It follows that below
\((p,p,\mathbf 1)\) both \(A_h\) and \(A_k\) belong to \(D\) and satisfy
\(\Theta(A_h)=\Theta(A_k)=\Theta^D=\mu\).

\emph{Fixing the reduction before making changes.}
Work with a generic through this condition. By the Wadge lemma in \(D\),
either \(A_h\leW A_k\) or \(A_k\leW\Rs\setminus A_h\).
Interchange the two copies if necessary. We have a fixed sign,
a target \(C\) equal to \(A_k\) or its complement in \(\Rs\), and a real
\(u\in\Rs\) coding a continuous map \(F_u\) on the reals of \(D\) with
\[
 (\forall z\in\Rs)\qquad z\in A_h\ \longleftrightarrow\ F_u(z)\in C.
\]
Use, for instance, codes by monotone maps on finite strings whose
output lengths tend to infinity along each input under consideration.
Evaluation on an individual real is absolute.

Take \(\delta\) with \(\delta_0<\delta<\kappa\) and a name \(\dot u\)
for \(u\) on the bounded product
\(\UU_\delta=\PP_\gamma^2\times\PP_{[\gamma,\delta)}\).
The truth lemma for the \emph{full product} supplies one condition
\[
 (p_0,p_1,p_2)\leq(p,p,\mathbf 1)
\]
in the generic forcing that \(\dot u\) codes the displayed reduction
on all of \(\Rs\), with this sign. Enlarge \(\delta\) to include the
support of the condition. Let
\[
 E(h)=\{h': h'\text{ is a finite change of }h,\ p_0\subseteq h'\}.
\]
For every \(h'\in E(h)\), the triple \((h',k,t)\) is generic through
the very same condition. Its full extension, \(\Rs\), and \(k\) have
not changed, so \eqref{eq:section} gives the same target \(C\).
Consequently, with \(u_{h'}=\dot u^{\,h',k,t\res\delta}\), we have
\begin{equation}\label{eq:uniform}
 \forall h'\in E(h)\ \forall z\in\Rs\qquad
 z\in A_{h'}\ \longleftrightarrow\ F_{u_{h'}}(z)\in C.
\end{equation}
The common bound \(\delta\) comes from one name. This argument makes
no assertion that a reduction on the reals of an early stage extends
to all derived reals.

\emph{The table in the derived model.}
In \(V[h,k,t\res\delta]\) we can form the set
\[
 T=\{(h',u_{h'}):h'\in E(h)\}
\]
by evaluation of a set name and Replacement. There are at most
\(\max(\omega,|\gamma|^V)\) finite changes, and the transitive closure
of the table has a bound of the same size, as measured by a ground
ordinal. Indeed each \(h'\) is a function on a subset of
\(\gamma\times\omega\) with ordinal values below \(\gamma\), and the
other entries are reals. A later bounded coordinate therefore makes
\(T\) hereditarily countable. A real in \(\Rs\) codes the entire table,
so \(T\in D\).

Fix the usual real codes for hereditarily countable sets by pointed
well-founded extensional relations. The notation \(c\leadsto x\) means
that the distinguished point collapses to \(x\). For codes in \(\Rs\)
decoding agrees in \(D\) and \(W\), by absoluteness of well-foundedness
and uniqueness of transitive collapse. Define, using \emph{all} codes,
\begin{equation}\label{eq:join}
 B=\{\langle c,z\rangle\in\Rs:
       \exists h'\in E(h)\ (c\leadsto h'\ \land\ z\in A_{h'})\}.
\end{equation}
In the present extension, by \eqref{eq:uniform} the membership test in
\eqref{eq:join} is equivalent to
\[
 \exists (h',v)\in T\ (c\leadsto h'\ \land\ F_v(z)\in C).
\]
This last definition is available in \(D\), so \(B\in D\). A code
\(c_0\in\Rs\) for \(h\) gives
\(A_h=\{z:\langle c_0,z\rangle\in B\}\).
Every \(\OD(A_h,x)\) surjection is thus definable from \(B\), ordinals
and a real coding \((c_0,x)\). This gives \(\Theta(B)=\mu\).

\emph{Invariance.}
Use \eqref{eq:join}, with \eqref{eq:section}, to define the forcing name
in every generic extension. It uses the fixed ground objects
\(a,\dot r,p_0,\varphi\). In particular each \(h'\) used here extends
\(p\). Arbitrary finite changes preserve \(E(h)\) as a set, \(W\), and
\(\Rs\). For each individual \(h'\) in that set, \(\dot r^{h'}\) is
unchanged. Thus \eqref{eq:join} is invariant even when the current
triple no longer extends \((p_0,p_1,p_2)\). The table and the target
were used only to prove membership in \(D\) below that condition.
\end{proof}

\section{The matrix in the ground model}\label{sec:matrix}

We spell out the form of covering used in the proof, following
\cite[Definitions~2.2--2.3]{LTW}. All the combinatorics in the next
definition and lemma is in \(V\).

\begin{definition}\label{def:cp}
For regular \(\lambda<\mu\), a \(\lambda\)-covering matrix on \(\mu\)
has entries \(K(i,\beta)\subseteq\beta\), for \(i<\lambda\) and
\(\beta<\mu\), subject to the following requirements.
\begin{enumerate}
\item Each column increases by inclusion and has union \(\beta\).
For all sufficiently large \(\beta\), every entry in the column is
properly contained in some later entry.
\item If \(\gamma<\beta\), each \(K(i,\gamma)\) is contained in
\(K(j,\beta)\) for some \(j<\lambda\).
\item For each \(X\in[\mu]^{\leq\lambda}\) there is \(\gamma_X<\mu\)
such that every \(X\cap K(i,\beta)\) is contained in some
\(K(j,\gamma_X)\).
\end{enumerate}
The property \(\CP(\mu,\lambda)\) says that for every such matrix there
is an unbounded \(Y\subseteq\mu\) such that each member of \([Y]^\lambda\)
is contained in an entry of the matrix.
\end{definition}

\begin{lemma}\label{lem:diagonal}
Let \(\mu=\kappa^+\) and \(\lambda=\cf(\kappa)\). Suppose the columns
increase with union \(\beta\), every entry has size \(<\kappa\), and
\begin{equation}\label{eq:transport}
 \forall i<\lambda\ \forall\beta,\tau<\mu\ \exists j<\lambda\qquad
 K(i,\beta)\cap\tau\subseteq K(j,\tau).
\end{equation}
Then \(K\) is a covering matrix witnessing \(\neg\CP(\mu,\lambda)\).
\end{lemma}

\begin{proof}
For \(\beta\geq\kappa\), smallness gives proper growth. Apply
\eqref{eq:transport} with a larger column for the second requirement
and with \(\tau=\sup X+1\) for the third. Given an unbounded \(Y\),
choose \(\tau<\mu\) with \(|Y\cap\tau|=\kappa\).
Recursively choose distinct
\(x_i\in(Y\cap\tau)\setminus K(i,\tau)\) for \(i<\lambda\).
At each step fewer than \(\kappa\) points are excluded. If an entry
covered \(\{x_i:i<\lambda\}\), then by \eqref{eq:transport} some
\(K(j,\tau)\) would cover it as well, contrary to the choice of \(x_j\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose equality holds in some collapse extension, the only remaining
possibility by Lemma~\ref{lem:stages}. If \(D\models\ADR\), the strict
bound already follows from \cite[Theorem~4.12]{LT}. Otherwise the
Solovay sequence supplies the set required in Lemma~\ref{lem:orbit}.
Pass to its product presentation and work in an extension witnessing
the conclusion of that lemma.

\emph{Uniform surjections.}
In \(D\), for \(0<\beta<\mu\), choose a surjection
\(f_\beta\colon\Rs\onto\beta\) by a single definition from \(B,\beta\).
Here are details to avoid a choice of real parameters. Since
\(\Theta(B)=\mu\), an \(\OD(B,y)\) surjection onto \(\beta\) exists
for some real \(y\), by truncating a longer one if necessary. Use
ordinal codes for definitions over rank segments of \(D\), including
the segment height, a formula and finitely many ordinal parameters.
Reflection gives such a code, and finite tuples of ordinals have a
definable set-like well-order. Take the least code which, for some
\(y\), defines a unique object over the indicated segment that is a
surjection in \(D\) onto \(\beta\). On input \(\langle y,x\rangle\)
evaluate the function so defined at \(x\) if the test succeeds for
\(y\), and return \(0\) otherwise. One successful section suffices
for surjectivity. Satisfaction for set structures makes this procedure
uniform.

\emph{Descent.}
Fix in \(V\) a strictly increasing cofinal sequence
\(\langle\gamma_i:i<\lambda\rangle\) in \(\kappa\) above the absorption
interval of Lemma~\ref{lem:orbit}. Use \(R_{\gamma_i}\) for the reals
of the product cut at \(\gamma_i\). Define
\[
 K(i,0)=\varnothing,\qquad
 K(i,\beta)=f_\beta[R_{\gamma_i}]\quad(0<\beta<\mu).
\]
We claim that \(K\in V\). Use the definition \eqref{eq:join} and the
procedure just described in the forcing language, assigning empty
entries if the defining hypotheses fail. Every finite change preserves
\(D,B\) and the sets \(R_{\gamma_i}\), so it preserves each assertion
\(\xi\in K(i,\beta)\). If two conditions forced opposite decisions,
one could take a generic through the first and change finitely many
values to meet the second. This would give opposite decisions in the
same extension with the same parameters. Thus the top condition decides
each assertion. Separation in \(V\) using the forcing relation recovers
the entire matrix.

\emph{Sizes and comparison of columns.}
The columns increase and cover because the stages exhaust \(\Rs\).
In \(D\) each entry is countable by Lemma~\ref{lem:stages}, so its order
type is below \(\kappa=\omega_1^D\). Order type is absolute, giving
\(|K(i,\beta)|^V<\kappa\). To see \eqref{eq:transport}, suppose that
\(K(i,\beta)\cap\tau\) is nonempty. Enumerate this set in \(D\) by
\(\langle\xi_n:n<\omega\rangle\), allowing repetitions. Using
\(\DC_{\R}\) from \(\AD^+\), choose in \(D\) a sequence of reals
\(y_n\) with \(f_\tau(y_n)=\xi_n\). One real codes this sequence, so
some \(R_{\gamma_j}\) contains all the \(y_n\). This proves the required
inclusion. The indices and entries are in \(V\), hence the same
inclusion holds there. Lemma~\ref{lem:diagonal} contradicts the assumed
covering property.
\end{proof}

\section{Changing the ground while keeping the derived model}\label{sec:pres}

In this section \(\kappa\) may also be regular. We first record the
effect of a small forcing. We then treat forcings that may add subsets
of \(\kappa\) but add no bounded subsets even in their square.

\begin{proposition}\label{prop:small}
Suppose \(\SSS\in V\) has size \(<\kappa\), \(s\) is \(\SSS\)-generic
and \(G\) is \(\PP\)-generic over \(V[s]\). There is a collapse generic
\(G'\) over \(V\) such that
\[
 V[s][G]=V[G'],\qquad D(V[s],\kappa)^G=D(V,\kappa)^{G'}.
\]
In particular the strict bound transfers to \(V[s]\).
\end{proposition}

\begin{proof}
Replace \(\SSS\) by an isomorphic poset on an ordinal below \(\kappa\).
Small forcing preserves the Woodin cardinals above its size. In the
strongness characterization, for a name for a subset of \(V_\nu\)
at a Woodin cardinal \(\nu>|\SSS|\), one codes its forcing relation
on names of rank below \(\nu\) into a ground predicate on \(V_\nu\).
Choose a cardinal strong below \(\nu\) for this predicate above the
rank of the recoded forcing. The witnessing embeddings lift using the
same \(s\), and agreement on the predicate gives agreement on the
interpreted subset at every required rank.

Choose an uncountable regular \(\chi\) with
\(|\SSS|<\chi<\kappa\). Absorb \(\SSS\) into the single coordinate
\(\Col(\omega,\chi)\). Indeed, the product has size \(\chi\) and
collapses \(\chi\) to be countable below every condition. In its
separative presentation, fix a name for a countable enumeration of
the generic filter. Below each node at level \(n\) choose a maximal
antichain of size \(\chi\) deciding the \(n\)-th item. Such antichains
exist since a \(\chi\)-cc cone would preserve \(\chi\). Refine an
antichain of size \(\chi\) to make the decisions. The resulting tree
is dense, since each condition in a generic filter occurs in the
enumeration and a node deciding that occurrence lies below it.
The tree is isomorphic to \(\chi^{<\omega}\).

This recoding leaves all later stage extensions unchanged, so both
presentations have the same \(\Rs\). The filter \(s\), viewed as a
subset of a small ordinal, is coded by a real at a bounded stage.
Thus \(s\in V(\Rs)\). Minimality gives
\(V[s](\Rs)=V(\Rs)\), and the definitions give the same \(D\).
The cardinal \(\mu\) is preserved. As usual, the truth of the ordinal
comparison is independent of the collapse generic, by homogeneity.
\end{proof}

\newpage
\begin{theorem}\label{thm:pres}
Let \(\QQ\in V\) be set forcing. Suppose one of the following holds.
\begin{enumerate}
\item \(\QQ\) adds no new subset of \(\kappa\).
\item \(\QQ\times\QQ\) adds no new bounded subset of \(\kappa\), and
\(\kappa\) remains a limit of Woodin cardinals in the one-factor and
two-factor extensions.
\end{enumerate}
If \(H\times G\) is generic for \(\QQ\times\PP\) over \(V\), then in
the common extension
\[
                         D(V[H],\kappa)^G=D(V,\kappa)^G.
\]
In either case the strict bound, if true in \(V\), holds in \(V[H]\).
\end{theorem}

\begin{proof}
Under (1) the cardinals through \(\kappa^+\) are preserved, since
well-orders on subsets of \(\kappa\) can be coded by subsets of
\(\kappa\). No bounded subsets of \(\kappa\) are added. In particular
\(V_{\nu+1}\) is unchanged for every ground Woodin \(\nu<\kappa\),
by induction using \(|V_\nu|=\nu\). The characterization by strength
for subsets of \(V_\nu\), witnessed by extenders below \(\nu\),
therefore still holds.

\emph{Common reals and descent.}
The collapse poset is the same in both grounds. A nice name for a real
at a cut \(\gamma<\kappa\) is coded by a subset of a ground ordinal
below \(\kappa\), so the reals at every cut agree. Let
\(W=V[G]\) and \(M=V(\Rs)\) as computed in \(W\). The filter \(H\)
is generic over \(W\), hence over \(M\), and
\begin{equation}\label{eq:MH}
                           V[H](\Rs)=M[H].
\end{equation}
Indeed the right side contains \(V[H]\) and \(\Rs\), while the left
side contains \(M\) and \(H\). For the latter inclusion, each
\(L(V_\alpha^V,\Rs)\) is computed there from the same parameters.

If \(A\subseteq\Rs\) is in \(M[H]\cap W\), then \(A\in M\). Choose a
\(\QQ\)-name \(\sigma\in M\) for \(A\) and a condition \(q\in H\)
forcing \(\sigma=\check A\) over \(W\). Then
\[
              A=\{x\in\Rs:q\acts_{\QQ}^{M}\check x\in\sigma\}.
\]
This follows from absoluteness of the atomic forcing relation, by
recursion on names for the same poset. Separation in \(M\) proves
the claim.

Write \(\A_0\) for the generator in \(W\) and \(\A_H\) for the one
computed over \(V[H]\). Since \(L(A,\Rs)\) is unchanged for old \(A\),
we have \(\A_0\subseteq\A_H\). By descent the reverse inclusion will
follow once we show that every \(A\in\A_H\) is in \(W\).

\emph{Case (1).}
Let \(N\in V\) be the collection of bounded names used in
Lemma~\ref{lem:stages}. They still suffice over \(V[H]\). A subset of
\(\Rs\) in \(V[H][G]\) has a \(\PP\)-name in \(V[H]\) contained in
\(N\times\PP\). Since this product has ground size at most \(\kappa\),
(1) puts that name in \(V\). Its interpretation belongs to \(W\).

\emph{Case (2).}
Suppose \(A\in\A_H\setminus W\). Choose a \(\QQ\)-name \(\sigma\in M\)
for \(A\) by \eqref{eq:MH}. In \(W\) take a condition \(q\in H\)
forcing that \(\sigma\) is a subset of \(\Rs\) outside the check name
for \(\mathcal P(\Rs)^W\) and that \(L(\sigma,\Rs)\models\AD^+\).
Let \(H_0,H_1\) be mutually generic over \(W\) through \((q,q)\).
The product hypothesis keeps the same \(\Rs\) over \(V[H_0,H_1]\).
By \eqref{eq:MH} applied to the product, both
\(A_i=\sigma^{H_i}\) belong to \(V[H_0,H_1](\Rs)\). The assertion
about \(L(A_i,\Rs)\) is absolute to the joint extension. Thus both
sets belong to \(D(V[H_0,H_1],\kappa)^G\).

Apply the Wadge lemma in that model. Either \(A_0\leW A_1\) or
\(A_1\leW\Rs\setminus A_0\). The reduction code is in \(\Rs\subseteq W\).
In the first case \(W[H_1]\) computes \(A_0\) from the code and \(A_1\).
In the second, \(W[H_0]\) computes \(A_1\). Either way one of the two
new sets belongs to \(W[H_0]\cap W[H_1]=W\), a contradiction.
Here the intersection fact for subsets of a ground set follows directly
by taking a rectangle forcing two one-factor names equal. Opposite
membership decisions on either side would conflict with a decision
on the other side.

We conclude that \(\A_H=\A_0\), and hence the two derived models are
equal. The successor of \(\kappa\) in \(V[H]\) is at least the ground
successor as an ordinal, giving the last assertion.
\end{proof}

\begin{remark}
For regular \(\kappa\), every \(<\kappa\)-closed forcing satisfies
the bounded-subset requirement also in its square. For example, the
forcing of partial functions from \(\kappa\) to \(\mu\) of size
\(<\kappa\), ordered by extension, collapses the old \(\mu\) onto a set
of size \(\kappa\) while leaving \(D\) fixed. If such a forcing also
preserves weak compactness of \(\kappa\), Wilson's theorem
\cite[Theorem~3.1]{LTW} gives \(D\models\ADR\), since
\(\Theta^D\leq\mu<(\kappa^+)^{V[H]}\). Compare
\cite[Corollary~3.8]{LTW}.
\end{remark}

\section{Separation at uncountable cofinality}\label{sec:sep}

After Corollary~2.13 of \cite{LTW} the authors ask whether \(\PFA\)
or even \(\MM\) implies the covering property for uncountable
cofinalities. The relevant obstruction follows from a forcing theorem
of Lambie-Hanson and Rinot. Preservation allows us to track the actual
derived model through the same construction.

\begin{theorem}\label{thm:sep}
Let \(\kappa\) be a singular limit of Woodin cardinals with
\(\lambda=\cf(\kappa)>\omega\). There is a forcing extension preserving
\(\kappa,\lambda,\mu\) and the new derived model, in the sense of
Theorem~\ref{thm:pres}, in which \(\neg\CP(\mu,\lambda)\) holds.
The forcing preserves \(\PFA\) and \(\MM\) whenever they hold in the
ground. It preserves the truth value of \(\Theta^D<\mu\).
\end{theorem}

\begin{proof}
Use \cite[Theorem~3.34(2)]{LR} with their
\((\theta,\lambda,\kappa)\) equal to our \((\lambda,\kappa,\mu)\).
The forcing is \(\lambda^+\)-directed closed and
\({<}\mu\)-distributive. It preserves the indicated cardinals and
cofinalities, adds no subset of \(\kappa\), and therefore preserves
\(D\) by Theorem~\ref{thm:pres}(1). Since
\(\lambda^+\geq\omega_2\), the preservation theorems of
K\"onig and Yoshinobu \cite{KY} for \(\PFA\) and Larson \cite{Larson}
for \(\MM\) apply. See also the discussion following
\cite[Theorem~3.45]{LR}.

The generic coloring \(c:[\mu]^2\to\lambda\) is locally small and
subadditive. Set \(K(i,\beta)=\{\alpha<\beta:c(\alpha,\beta)\leq i\}\).
These sets have size \(<\kappa\) and increase with union \(\beta\).
For \(\alpha<\gamma<\beta\), subadditivity gives
\[
\begin{aligned}
 c(\alpha,\beta)&\leq\max\{c(\alpha,\gamma),c(\gamma,\beta)\},\\
 c(\alpha,\gamma)&\leq\max\{c(\alpha,\beta),c(\gamma,\beta)\}.
\end{aligned}
\]
Thus \(K(j,\gamma)=K(j,\beta)\cap\gamma\) whenever
\(j\geq c(\gamma,\beta)\). Raising the row to at least this value
gives \eqref{eq:transport} in both directions. Lemma~\ref{lem:diagonal}
finishes the proof.
\end{proof}

\begin{corollary}\label{cor:mm}
Suppose there is a supercompact cardinal \(\tau\) below a limit
\(\kappa\) of Woodin cardinals with \(\cf(\kappa)=\omega_1\).
There is a forcing extension in which \(\kappa\) is still such a limit
of cofinality \(\omega_1\) and
\[
 \MM\quad+\quad\Theta^{D(V,\kappa)}<(\kappa^+)^V
       \quad+\quad\neg\CP(\kappa^+,\omega_1)
\]
hold, with \(V\) here denoting the final universe.
\end{corollary}

\begin{proof}
First use Corollary~\ref{cor:pfa}(2) in the original ground. Force
\(\MM\) by the standard semiproper iteration of size \(\tau\)
from the proof of \cite[Theorem~5]{FMS}. It preserves \(\omega_1\)
and hence the cofinality of \(\kappa\), by the old cofinal map from
\(\omega_1\). Proposition~\ref{prop:small} transfers the strict bound.
Apply Theorem~\ref{thm:sep} in this intermediate universe.
\end{proof}

Thus the covering hypothesis can fail while the strict bound holds,
even under \(\MM\). The construction leaves open whether a different
argument from \(\PFA\) yields the strict bound at every singular
cofinality.

\appendix
\section{Two presentations of the sets of reals}\label{app:models}

We justify the agreement used in Definition~\ref{def:model}. The point
is specific to the collapse. For an arbitrary set in a forcing extension,
minimality alone does not identify the model it generates with an
outer relative \(\HOD\) \cite[discussion after Fact~2.6]{HS}.

\begin{lemma}
Let \(S=\HOD^{V[G]}_{V\cup\Rs\cup\{\Rs\}}\). Then \(M\subseteq S\)
and \(\mathcal P(\Rs)\cap S=\mathcal P(\Rs)\cap M\).
\end{lemma}

\begin{proof}
Since \(S\) is a transitive model of \(\ZF\) containing \(V\) and
\(\Rs\), minimality gives the inclusion. Suppose \(A\in S\) is a
subset of \(\Rs\). Fix a formula defining membership in \(A\) in
\(V[G]\) from \(a\in V\), \(\Rs\) and a real \(r\in\Rs\). As before
we may bundle the other parameters into these. Fix
\(\dot r\in V\) supported below \(\gamma<\kappa\), and put
\(g=G\res\gamma\). Then \(g\in M\), since a later bounded stage
contains a real coding \(g\) as a hereditarily countable object.

Form in \(V\) the set \(U\) of triples \((\beta,\sigma,p)\) with
\(\gamma\leq\beta<\kappa\), \(\sigma\) a nice \(\PP_\beta\)-name for
a real, \(p\in\PP_\beta\), and
\[
 p\acts_{\PP}\varphi(\sigma,\check a,\dot r,\dot{\R}^{*}).
\]
For \(x\in\Rs\), the following test is available in \(M\).
There must be a triple in \(U\) and a real in \(\Rs\) coding a
\(V\)-generic \(h\) for \(\PP_\beta\) such that
\[
                h\res\gamma=g,\qquad p\subseteq h,\qquad \sigma^h=x.
\]
For genericity use the ground sequence, indexed by \(\beta<\kappa\),
of the collections of ground dense sets. If \(x\in A\), take a
bounded name for \(x\), use the truth lemma and then enlarge \(\beta\)
to include the condition. The actual initial generic is coded at a
later bounded stage, so the test succeeds.

Conversely, let \(h\) witness the test. Its code occurs in
\(V[G\res\zeta]\) for some \(\zeta>\beta\). By the intermediate model
theorem this stage is a forcing extension of \(V[h]\) by a quotient
of size \(<\kappa\), since the Boolean completion of \(\PP_\zeta\)
has size \(<\kappa\) in \(V\). Choose a ground regular \(\chi<\kappa\)
above \(\zeta\) and that size bound. It is still regular in \(V[h]\).
Over \(V[h]\), both the quotient followed by
\(\PP_{[\zeta,\chi+1)}\) and the forcing
\(\PP_{[\beta,\chi+1)}\) have dense subsets of size at most \(\chi\)
and collapse \(\chi\) to be countable. By the tree argument in
Proposition~\ref{prop:small} they are forcing equivalent. Thus we can
extend \(h\) through the coordinate \(\chi\) to give exactly
\(V[G\res(\chi+1)]\). Append the original tail. The resulting generic
gives the same full extension, the same \(\Rs\), and the same \(r\).
It extends \(p\) and interprets \(\sigma\) as \(x\), so \(x\in A\).
Separation in \(M\) now gives \(A\in M\).
\end{proof}

\newpage
\section{A direct check of the two applications}\label{app:pid}

The matrix obtained from equality in Section~\ref{sec:matrix} has
the two-way inclusion \eqref{eq:transport}. We give the short arguments
in the spirit of \cite{Viale} to make explicit how the two hypotheses
of Corollary~\ref{cor:pfa} rule out this particular matrix.

\paragraph{Countable cofinality.}
Assume \(\lambda=\omega\). In the ground let \(I\) consist of the
countable \(X\subseteq\mu\) meeting each \(K(n,\beta)\) in a finite
set. This is a P-ideal. Given \(X_n\in I\) for \(n<\omega\), choose
\(\tau<\mu\) above their union. Then
\[
                 Z=\bigcup_{n<\omega}(X_n\setminus K(n,\tau))
\]
almost contains each \(X_n\). For fixed \(m\), only the finitely many
terms with \(n<m\) can meet \(K(m,\tau)\), and each meets it finitely.
By \eqref{eq:transport}, \(Z\in I\).

The P-ideal dichotomy gives either an uncountable set all of whose
countable subsets are in \(I\), or a countable cover of \(\mu\) by
sets orthogonal to \(I\). The first is impossible. Take \(\omega_1\)
points, bound them by a column, and choose an infinite countable subset
of the points in one row. In the second case some member \(Y\) of the
cover is unbounded. Choose \(\tau<\mu\) and distinct points
\(x_n\in(Y\cap\tau)\setminus K(n,\tau)\) just as in
Lemma~\ref{lem:diagonal}. These points meet each row of column \(\tau\)
only finitely often and hence form an infinite member of \(I\) inside
\(Y\), again impossible.

\paragraph{Strong compactness.}
Extend the co-bounded filter on \(\mu\) to a \(\tau\)-complete
ultrafilter \(U\), using strong compactness of \(\tau\). For each
\(\xi<\mu\), some \(i<\lambda\) satisfies
\(\{\beta<\mu:\xi\in K(i,\beta)\}\in U\), by \(\lambda<\tau\).
One \(i\) works on an unbounded \(Y\). For \(X\in[Y]^\lambda\),
intersect the corresponding \(\lambda\) members of \(U\) to find
a single \(\beta\) with \(X\subseteq K(i,\beta)\). This contradicts
Lemma~\ref{lem:diagonal}.

\section*{Provenance and verification}

The starting point was the finite-change construction in the partial
Lean development \cite{Repo}. Sections~\ref{sec:orbit} and
\ref{sec:matrix} give the set-theoretic argument independently of its
abstract hypotheses. The Lean files check selected implications,
including a version of the matrix argument. They do not formalize the
full theorem. In particular the descent argument here applies to a
specific name in the ground forcing language.

OpenAI Codex was used extensively for mathematical reasoning, reconstruction
of the argument, the preservation and separation results, literature
searches and preparation of the manuscript. This is an unrefereed
preprint. No independent human verification is claimed.

\medskip
\noindent{\footnotesize \copyright\ 2026 Suhan Li.
Licensed under the \href{https://creativecommons.org/licenses/by/4.0/}
{Creative Commons Attribution 4.0 International License (CC~BY~4.0)}.}
\end{document}